\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=29mm,top=28mm,bottom=27mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{amsmath,amsthm,booktabs,array}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{xcolor,tikz,fancyhdr}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent]{hyperref}
\definecolor{ink}{HTML}{183147}
\definecolor{accent}{HTML}{006969}
\definecolor{secondary}{HTML}{465968}
\hypersetup{pdftitle={Bounds on the Track Number of Planar Graphs},pdfauthor={Henry He},
  pdfsubject={Graph theory and formal verification},
  pdfkeywords={track layouts, planar graphs, graph drawing, Lean}}
\newcommand{\tn}{\operatorname{tn}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\term}[1]{\par\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\prooflink}{\href{https://github.com/HenryHe520/planar-track-bounds/tree/v1}{\texttt{HenryHe520/planar-track-bounds}, tag \texttt{v1}}}
\newtheorem*{mainthm}{Theorem}
\title{\vspace{-3.1em}\LARGE\bfseries\color{ink}Bounds on the Track Number of Planar Graphs}
\author{Henry He\\[2pt]
  \small Beijing Institute of Technology\\
  \small\href{mailto:1120242239@bit.edu.cn}{\nolinkurl{1120242239@bit.edu.cn}}\quad
  \small\href{https://orcid.org/0009-0002-4021-070X}{ORCID 0009-0002-4021-070X}}
\date{\small Preprint \enspace$\cdot$\enspace v1\enspace$\cdot$\enspace\href{https://doi.org/10.5281/zenodo.25917944}{doi:\nolinkurl{10.5281/zenodo.25917944}}\enspace$\cdot$\enspace
  \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
Let \(M\) be the maximum track number among finite simple planar graphs.
We prove that \(12\le M\le 108\). For the lower bound we use repeated
subdivisions of triangular faces. Comparing disjoint copies in a
hypothetical layout yields a family of coloured graphs in which a
projection must lose neighbours. For the upper bound we partition a rooted
graph into vertical paths and order the paths using signed rows. The full
proof is formalized in Lean 4.
\end{abstract}

\section{The problem}

Can one place the vertices of a graph on a small number of parallel lines
so that, between any two lines, the edges do not cross? In a \emph{track
layout} the lines are ordered independent sets. Each vertex belongs
to exactly one track, and its track order must work simultaneously for
all the other tracks. Write \(\tn(G)\) for the least number of tracks
admitting such a layout. We consider finite simple graphs, with no
restriction on the number of vertices or the maximum degree.

\begin{mainthm}
The maximum \(M\) of \(\tn(G)\) over all finite simple planar graphs
satisfies
\[
                         \boxed{12\le M\le 108}.
\]
\end{mainthm}

\noindent
We use a colouring \(t:V(G)\to\{1,\ldots,k\}\) and a bijection \(\sigma\)
from the vertices to the positions in a linear order. The colouring must
be proper. For any two edges \(uv,xy\), the order condition is
\begin{equation}\label{eq:order}
  t(u)=t(x),\quad t(v)=t(y),\quad \sigma(u)<\sigma(x)
      \quad\Longrightarrow\quad \sigma(v)\le \sigma(y).
\end{equation}
Equality on the right permits a common endpoint. Concatenating the
individual track orders gives such a global order, and restriction
recovers them. Empty tracks are allowed.

The lower-bound construction of Dujmovi\'c, P\'or and Wood
\cite[Lemma~24]{dpw} uses repeated copies to exclude colours. Pupyrev
\cite[Corollary~1]{pup} exploited this construction for planar graphs.
Here we repeat a two-vertex extension at every edge and keep track of
which neighbours disappear when we pass to a new copy. For the upper
bound we use the layered partitions of Dujmovi\'c et al.\ \cite{dj}
and order the individual paths in a tripod. This permits a column to
change rows when a horizontal edge would prevent a consistent assignment
of tracks.

\term{Scope of the proof}
This paper describes the construction and its counting arguments. The
full proof, including the local case analyses, is the accompanying Lean
file \code{PlanarTrackBounds.lean}. Its statement uses a crossing-free
straight-line drawing as the definition of planarity. For finite simple
graphs this is equivalent to the usual definition by F\'ary's
theorem~\cite{fary}. We use that equivalence to interpret the result
for the usual class of planar graphs.

\newpage
\section{The obstruction to eleven tracks}\label{sec:lower}

Start with a triangle. In each bounded triangular face insert its
barycentre and join it to the three corners. Repeat in all the new faces,
generation by generation. Write \(T_\infty\) for the countable union
and \(G_n\) for the subgraph induced by the first \(n\) vertices, with a
fixed order within each generation. At each stage the new faces have
pairwise disjoint interiors, and each new segment lies in its parent
triangle. In
particular each \(G_n\) has the required plane drawing.

\subsection{Passing to the limit}

Suppose that each \(G_n\) has an eleven-track layout. Fix a nonprincipal
ultrafilter \(\mathcal U\) on the positive integers. For each vertex take
its colour on a set belonging to \(\mathcal U\). Such a colour exists
and is unique because the palette is finite. Use the sequence of its
positions, modulo equality on a set in \(\mathcal U\), for its position
in the limit order. Values before the vertex appears have no effect.
Two distinct vertices have distinct positions, and a violation of
properness or of \eqref{eq:order} would already occur in some finite
layout. We thus obtain a layout of \(T_\infty\), allowing the positions
to belong to an arbitrary linear order.

We need only the following subgraph. Begin with an edge \(uv\). For
each \(i\ge1\) add two fresh vertices \(x_i,y_i\), adjacent to each
other and to both endpoints of \(uv\). Repeat this operation on each of
the five new edges of every pair, with all new vertices distinct.
Write \(uv\Rightarrow x_i y_i\) for an extension. The subgraphs rooted
at the different \(x_i y_i\), including all their descendants, are
vertex-disjoint copies of the entire construction.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
  v/.style={circle,fill=ink,inner sep=1.6pt},e/.style={line width=.7pt,ink}]
  \coordinate (u) at (0,0); \coordinate (v) at (4,0);
  \coordinate (w) at (2,2.37); \coordinate (x) at (2,1.30);
  \coordinate (y) at (2,.49);
  \draw[secondary!70,densely dashed] (u)--(w)--(v);
  \draw[e] (u)--(v) (u)--(x)--(v);
  \draw[accent,line width=.95pt] (u)--(y)--(v) (x)--(y);
  \foreach \a in {u,v,w,x,y}{\node[v] at (\a) {};}
  \node[below] at (u) {\(u\)}; \node[below] at (v) {\(v\)};
  \node[above] at (w) {\(w\)};
  \node[right=3pt] at (x) {\(x_i\)}; \node[right=3pt] at (y) {\(y_i\)};
  \begin{scope}[xshift=6.2cm]
    \draw[secondary!65] (-.3,1.95)--(4.5,1.95) (-.3,.21)--(4.5,.21);
    \draw[e] (0,1.95)--(2.1,.21)--(4.2,1.95);
    \draw[accent,dashed,line width=.95pt] (1.57,1.95)--(3.63,.21);
    \foreach \x in {0,1.57,4.2}{\node[v] at (\x,1.95) {};}
    \node[v] at (2.1,.21) {}; \node[v,fill=accent] at (3.63,.21) {};
    \node[above] at (0,1.95) {\(\ell\)}; \node[above] at (1.57,1.95) {\(z\)};
    \node[above] at (4.2,1.95) {\(r\)};
    \node[below] at (2.1,.21) {\(p\)}; \node[below] at (3.63,.21) {\(q\)};
  \end{scope}
\end{tikzpicture}

\parbox{.96\linewidth}{\small\textbf{Figure 1.} Left, an extension along
\(uv\) using two successive subdivisions, drawn schematically. Right,
if \(\ell\) and \(r\) see \(p\), a vertex \(z\) between them cannot see
a different \(q\) on the track of \(p\). The dashed edge would cross \(rp\)
when \(p<q\).}
\end{center}

Every edge created in the subdivision bounds a triangle at some stage.
One may repeatedly choose the subtriangle retaining that edge. Two
successive subdivisions along it give the required adjacent pair, at
arbitrarily late generations. Enumerate the extensions with ancestors
first, and use two previously unused generations at each step. This
embeds the repeated extension as a subgraph of \(T_\infty\). On each
edge retain infinitely many child pairs with the same ordered pair of
colours, then repeat on the retained edges. This pruning preserves the
recursive form.

\term{The order constraint}
If \(\ell<z<r\) on a track and both \(\ell,r\) are adjacent to \(p\),
then the only possible neighbour of \(z\) on the track of \(p\) is \(p\)
itself. Indeed, either strict order of \(p,q\) contradicts
\eqref{eq:order}. We use this observation both across copies and within
a single copy.

\newpage
\subsection{Comparing different copies}

Take the copies rooted at the pairs on a fixed base edge. For a template
vertex \(s\), denote its position in copy \(i\) by \(o_i(s)\) and its
limiting colour by \(C(s)\). For \(\delta\in\{<,>\}\), set
\[
 s\,R_\delta\,t
 \quad\Longleftrightarrow\quad
 \mathcal U i\;\mathcal U j\;[o_i(s)\ \delta\ o_j(t)].
\]
The notation \(\mathcal U i\) means that the set of indices \(i\)
satisfying what follows belongs to \(\mathcal U\). The order of the
quantifiers matters. Disjointness gives exactly one direction for each
ordered pair, even for \(s=t\). Each relation is transitive. Indeed, for
almost all \(i\) one can choose an intermediate \(j\) consistent both
with the first comparison and with almost all final indices.

Identify \(s,t\) if their limiting colours agree and for one direction
\(\delta\) both \(sR_\delta t\) and \(tR_\delta s\) hold. This is an
equivalence relation. In the transitivity check the two directions at
the intermediate point must agree, since each implies a self-comparison
there. Suppose \(s,t\) are identified, \(ss',tt'\) are edges and
\(C(s')=C(t')\). Applying \eqref{eq:order} to distinct copies transfers
the strict comparison at \(s,t\) to \(s',t'\). Thus \(s',t'\) are also
identified. In particular, the quotient is properly coloured and
\begin{equation}\label{eq:unique}
       \text{each of its vertices has at most one neighbour of each colour.}
\end{equation}

Call the classes of the two initial endpoints of the copy its \emph{roots}.
If \(s\) is such an endpoint and \(t\) is equivalent to \(s\), then
for almost every \(i\) the point \(o_i(t)\) lies between two occurrences
of \(s\) of that colour. This follows by using the two comparisons in
opposite roles. Both outside occurrences see the two endpoints of the
base edge. Figure~1 now excludes both base colours from the neighbours
of the entire class of \(s\), since the base endpoints are outside the
copies.

\subsection{Projection and loss of neighbours}

We retain the quotient, its roots and the extensions that give the
marked pairs \(uv\Rightarrow xy\). Call these data a \emph{frame}.
An ordered realization is a layout of the extension template with a
colour-preserving map onto the frame. Only the template needs to be
ordered. A class is \emph{marked} if it occurs as a child. Every nonroot
class is marked, and a root may also be marked.

Starting with any marked pair in a frame \(F\), repeat the construction
in its realization to obtain a frame \(D\) and a
colour-preserving graph homomorphism \(f:D\to F\). The new roots
\(a,b\) map to \(x,y\).

Here is why the map can be kept throughout the iteration. The old
classes of the copy roots are fixed by the pruning and \eqref{eq:unique}.
Once the old class of a vertex stabilizes along \(\mathcal U\), the
limiting colour of a neighbour determines its old class. Induct along
finite paths. Refine the new equivalence by equality of the resulting
old classes. The transfer argument still works by \eqref{eq:unique} in
\(F\). Take the limit of the orders within copies and prune again,
retaining just the resulting vertices and edges for the new quotient.
Every image vertex occurs as a child in \(F\), since each vertex
used in a copy is a child of some old edge.

The map \(f\) is injective on each neighbourhood by \eqref{eq:unique}
in \(D\). Consequently, if \(S\subseteq N_F(fz)\) is disjoint from
\(f(N_D(z))\), then
\begin{equation}\label{eq:loss}
                  \deg_D(z)+|S|\le\deg_F(fz).
\end{equation}
For either root we can take \(S=\{u,v\}\). In using \eqref{eq:loss}
under composition one only compares neighbours of a specified vertex.
Two distant vertices bearing the same old label need not coincide.

\newpage
\subsection{A minimum degree argument}

Fix a vertex \(w\) of a frame. In its realization, choose three disjoint
pairs of the prescribed colours on an edge \(wp\), as late as desired.
The orders of their first and second vertices agree by
\eqref{eq:order}. Keep the middle pair \(x,y\) and continue on \(wx\)
and \(wy\). Write \(p\to(x,y)\) for the resulting rule in the
neighbourhood of \(w\). By Figure~1, the next pair below \(x\) avoids
the colour of \(p\). If a new child repeats the colour of \(y\), it
still lies between the two outside occurrences of that colour, so the
exclusion persists for one more step.

Among the colours of neighbours created after the chosen representative
of \(w\), take a minimal nonempty set closed under all admissible
middle-pair choices. By \eqref{eq:unique} it corresponds to a set \(K\) of
neighbours of \(w\), called a \emph{core}. Every nonempty proper subset
is entered by a rule whose parent lies outside that subset, since
otherwise the complement would suffice. In particular every member is
a child. Each sees a parent and two children different from that parent.
The further consequences of the middle-pair argument used below are
\[
 |K|\ge5,\qquad \delta(F[K])\ge3,\qquad
 |K|=5\ \Longrightarrow\ F[K]\text{ is complete}.
\]
If \(|K|=6\), two vertices of degree three in \(F[K]\) cannot be
adjacent. For example, a child of internal degree three must reuse
its sibling's colour at the next step, since its parent is excluded.
That sibling colour then sees the parent, the first child and two more
colours. In particular two children of internal degree three cannot
be siblings. If only two colours had larger degree, choose one as
parent. Its children would have to include the other. Following the
degree-three child now forces that same sibling colour repeatedly.
Its inherited exclusion eventually forbids both possible high-degree
colours as children, a contradiction. Thus at least three colours
have degree at least four, giving \(|K|\ge5\).
Iterating the exclusions gives the other small-core restrictions
proved in \code{Twelve.Life.extract} and its dependencies.

Let \(m\) be the least degree among all vertices of the family of
frames closed under these steps. The core gives \(m\ge5\), while each
root avoids two colours besides its own, giving \(m\le8\).
A vertex occurring as a child has degree at least \(m+2\) by
\eqref{eq:loss}. Call vertices of degree less than \(m+2\)
\emph{low}. They can only be roots, and no projection step has a low
vertex in its image.

\term{If \(m\ge7\)}
Choose a vertex \(c\) of degree \(m\) and a core \(K\) there. Both roots
are low. A projection whose image consists of marked vertices and
meets \(K\) exists, since each core vertex occurs as a child.
Among these projections minimize the number of surviving labels in
\(N(c)\). If a
surviving core label has a marked representative, project again at that
representative. Minimality implies that every surviving neighbour label
had a marked representative before this step. Each such representative
has degree at least nine, has lost \(c\), and had at most ten old
neighbours. It must retain every other neighbour label.

That is impossible. The other root does not survive. Starting from the
root edge, the generation rule shows that no edge \(cp\) can have a
surviving endpoint \(p\). Indeed, a surviving child of \(cp\) would
have had to retain \(p\), and \(c\) itself cannot occur as a child.
Hence only roots of the chosen frame can bear core labels. For a
representative of \(x\in K\) we get
\[
                 m\le 10-1-\deg_{F[K]}(x)+1\le7,
\]
since \(c\) and all but at most one core neighbour are lost. Equality
requires adjacent core labels of internal degree three. The other low
root is outside \(K\), so \(5\le |K|\le6\). Both sizes are excluded.

\newpage
\subsection{The two remaining degrees}

We describe the reductions used in the two longer cases. All degrees
refer to the current frame unless an old label is specified.

\term{If \(m=6\)}
Let \(c\) have degree six and let \(d\) be its partner root. The key
local calculation compares the two cores when adjacent low vertices
jointly miss three colours. After removing the root colours and the
missing colours only six colours remain. A common colour in the two
cores must then be represented by the same vertex on both sides.
Following these shared vertices through \eqref{eq:loss} rules out this
joint omission. The resulting neighbourhood analysis in
\code{Twelve.noSix} forces \(d\) to have degree eight. The five vertices
in \(N(c)\setminus\{d\}\) form a clique \(K\), exactly two of them
adjacent to \(d\). Denote these two shared labels by \(x,y\).

First project along \(cd\Rightarrow xy\). The image omits the low
vertex \(c\). Any preimage of \(d\) would lose \(c\) and have degree
at most seven. It would be a new root, but the two new roots map to
\(x,y\). All subsequent images therefore omit \(c,d\).

Here the decisive issue is which labels can appear first. In the
projections used in \code{Six.Room}, retaining a marked representative
from \(K\) forces all five labels to be represented. A marked
representative of either shared label has lost both \(c,d\), hence has
degree exactly eight and retains every other old neighbour. In particular
it has a neighbour bearing the other shared label, also of degree at most
eight. The degree calculation for a marked vertex of degree eight forces
that neighbour to be on its generating edge. A marked pair cannot have
both labels in \(K\), as proved in \code{Stripped.noPair}. Projecting
at a marked representative of a nonshared clique label gives a frame
still requiring all five labels, with neither root shared. Neither
shared label can be the first to appear.

\term{If \(m=5\)}
Here \(K=N(c)\) is a five-vertex clique. In a subsequent projection
omitting \(c\), call a vertex \emph{inside} if its old label belongs to
\(K\). Let \(E\) be the five colours outside those of \(K\cup\{c\}\).
An inside vertex sees at most four inside labels and only colours in
\(E\) on its outside neighbours. If it misses an outside colour, its core meets
both groups. The entering rule then gives an outside parent with an
inside child. Projecting at that pair again gives an inside root
missing an outside colour.

The proof reduces this iteration to four inside colours \(I\) and the
five outside colours \(E\). If a clique label is absent when such a
vertex exists, that label stays absent in all later projections.
The four-colour reduction then applies
directly. If this cannot happen, all five labels persist whenever the
above iteration is possible. Using that persistence, \code{Five.strong}
selects a clique with a distinguished label that can be omitted from the
effective neighbourhood of the new root. The projection inequality
continues to hold for the remaining colours with inside degrees capped
at eight. In this case the extra loss needed for the cap comes from the
omitted label. The two alternatives are assembled in \code{Twelve.mustFour}.

\term{The finite check}
The effective neighbourhood consists of the neighbours with colours
in \(I\cup E\) and contains the whole core. The root uses one colour
of \(I\) and misses another, as well as one
colour of \(E\). Its effective neighbourhood thus occupies at most two
inside and four outside positions, of which at least five are needed.
For each candidate rule one records the known adjacencies and upper
bounds on the six degrees. Projecting subtracts the lost neighbours.
A rule is discarded if the resulting bounds are impossible or if its
children cannot continue with the required colour exclusions. Unknown
adjacencies are split into the two alternatives. The proof of
\code{FourLocal.impossible} checks these finite certificates and proves
that the tests preserve every realizable case. This contradicts the
iteration above. By compactness some finite \(G_n\) has no eleven-track
layout, as required.

\newpage
\section{Constructing the layout}\label{sec:upper}

We first decompose
a rooted graph into vertical paths, called \emph{columns}. We group up
to three columns into a tripod and partition tripods into bags. A layout
of the column graph will use four bag labels, three row residues and
three slots per row. Expanding each column costs a further factor of
three. In particular, we need a layout of the column graph that uses
one common order at every interface between bags.

\subsection{From the drawing to two quotients}

Take a straight-line drawing of \(G\). A sufficiently fine triangulated
square grid admits disjoint connected regions for the vertices of \(G\)
such that the two regions for each edge touch. To see the role of
fineness, take small disjoint neighbourhoods of the vertices. The
remaining closed portions of distinct edges are separated by positive
distances. This leaves room to follow each segment by grid vertices,
assigning the two ends of the resulting chain to the endpoint regions.
The grid rim supplies an extra root region. Extend all the regions to a
connected partition of the grid, and join touching regions to form \(P\).
Thus \(P\) contains \(G\) as a subgraph. Write \(r\) for the root and
\(L(v)=\operatorname{dist}_P(r,v)\).

The grid supplies two kinds of information. First, the contact graph
excludes disjoint connected branch sets for \(K_5\) and \(K_{3,3}\).
Second, suppose a remaining connected component away from the root
has as its entire boundary three pairwise touching old regions. Colour
the latter distinctly and colour the component with these three colours.
A triangle with all three colours and at least one vertex of the
component exists. Both properties are proved by counting on grid
triangles.

\term{Tripods}
Use the vertical-path decomposition of \cite[Theorem~15 and
Lemma~17]{dj}, with the following choices of endpoints. Start with the
root. Maintain that the earlier tripods touching any unprocessed
component form a clique of size at most three. At every unprocessed
vertex not yet adjacent to the old part, fix a predecessor with smaller
\(L\). Follow these predecessors, stopping at the first vertex adjacent
to the old part. The \emph{foot} of this path is the earliest old
tripod it touches there. Paths that meet have a common tail, so paths
with different feet are disjoint.
For a boundary of size three these feet give the three colours in the
triangle argument. Retain a subset of the paths from new vertices of
the selected triangle that together touch every boundary tripod.
These paths form the next tripod. Smaller boundaries use at most two
paths. The boundary condition is preserved, so the process covers \(P\).

The retained columns have distinct feet within a nonroot tripod and
meet one another pairwise by edges. A column has at most one vertex in
each \(L\)-layer. All its contacts with older tripods are at its
shallowest vertex. Keeping these contact restrictions is important for
the later choice of slots. Related choices in tripod decompositions are
discussed by Pupyrev~\cite{reorder}.

Contract columns individually to obtain \(J\), and contract whole
tripods to obtain \(H\). In \(H\) each tripod has a clique of earlier
neighbours. The new distance \(d\) in \(H\) from the root tripod will
be used to form bags. The original distance \(L\) reappears only when
we expand columns.

\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\toprule
Graph & Vertex represents & Coordinate used in the proof\\
\midrule
\(P\) & a grid region & root distance \(L\)\\
\(J\) & a column in \(P\) & final row \(y\) and slot \(j\)\\
\(H\) & a tripod in \(P\) & root distance \(d\) and signed row \(Y\)\\
\bottomrule
\end{tabular}
\end{center}

\newpage
\subsection{Contacts and orders inside a bag}

A \emph{bag} is a component of a single \(d\)-layer in \(H\). The
neighbours of a nonroot bag in the preceding layer form a clique and
lie in one parent bag. For two columns in a bag, record a contact if
they are adjacent in \(J\) or if both touch the same child bag. This
second kind of contact matters because the two columns may see different
vertices of that child.

\term{A parity condition}
The grid proof keeps the following property of \(J\). After removing
any connected set \(X\), possibly empty, label the remaining edges
symmetrically by \(\lambda(uv)\in\mathbb F_2\). If every triangle has
sum zero, then there is a function \(\phi\) with
\[
                \lambda(uv)=\phi(u)+\phi(v)
                \qquad(uv\in E(J-X)).
\]
To obtain this, lift the labels to grid edges and set internal labels of
contracted regions to zero. Across two incident faces, toggling a shared
edge changes the two face sums together. The faces incident with the
connected deleted region allow the defects to be moved together and
cancelled in pairs. The resulting grid potential is constant on each
surviving contracted region and descends to the quotient.

For example, if a child bag touches a column \(x\) and a column of
another tripod, one can find a column \(z\) in a tripod different from
that of \(x\), with \(xz\) an edge and a common neighbour in the child
bag. The proof constructs a forbidden labelling if such a triangle is
absent. The freedom to choose \(z\) is essential here. This is the
contact argument in \code{Details.hitLeave}.

\term{Signed rows}
When two parent columns have the same final row and slot and meet the same
child bag, the parent may have to prescribe an order to that child.
For a request from \(z\) to \(w\), the receivers of \(z\) must weakly
precede those of \(w\) whenever the receivers share a track in the
child. There will be at most one such ordered request per child. In the
absence of a request put the earliest tripod of the bag alone in row
zero. Otherwise let \(A,B\) be the two parent tripods in the request.
Put in row zero precisely the tripods touching both \(A\) and \(B\).

Moving to an earlier adjacent tripod in the bag preserves neighbours
in the parent layer, because earlier neighbours form a clique. Row
zero is therefore connected. Two earlier row neighbours would give a
\(K_5\) with \(A,B\), and three row neighbours would give a
\(K_{3,3}\) with \(A,B\) and the central tripod. Hence row zero is a
path. A request is admitted only when that path has an orientation
consistent with the required order. No component off it can see
both \(A\) and \(B\), since its
earliest tripod would see both. Put components seeing \(A\) on the
negative side and the others on the positive side.

Let \(Y\) be signed distance to row zero within the bag. Adjacent
tripods have row difference at most one. A component of a nonzero
row is a path whose neighbours in the next inner row occupy one
position or two consecutive positions. In fact, an edge in the bag
cannot have three common neighbours in that bag, by contraction of
the shallower layers. Together with the clique condition on earlier
neighbours this prevents branching along the path. Order the paths
lexicographically by the endpoints of their inner contact intervals,
orienting each path to respect these contacts. This produces weakly
ordered edges between consecutive rows and leaves freedom to break ties.

\newpage
\subsection{Three slots per row}

The local colour of a column \(z\) will be
\[
                 \bigl(y(z)\bmod 3,\ j(z)\bigr),
                 \qquad j(z)\in\{0,1,2\}.
\]
Initially \(z\) has the row of its tripod. The final row \(y(z)\) is
allowed to differ by one. The order on a local colour compares final
rows first and then positions within that row. We explain why the
slot choice and the order must be made together.

\term{A horizontal edge}
Consider two adjacent tripods \(A,B\) in one row, with \(A\) created
first. Call a column visible if it has a contact with the other tripod.
At most two columns of \(A\) are visible. Otherwise the three columns,
the region of \(B\) enlarged by the relevant child bags, and the
connected region consisting of all tripods of distance at most \(d(A)\)
except \(A,B\) supply the five branch sets of a \(K_5\) minor.

Suppose first that at most two columns of \(B\) are visible. Two sets
of size two chosen from three slots have to overlap. The relevant
choice is therefore which pair may share a slot. Such a pair must be
nonadjacent. If it meets a common child bag, that child must be unique
and its row-zero path must allow the prescribed order. The minor
exclusions and the contact argument give a permissible pairing in the
case of two visible columns on each side. Permuting the slots at \(B\)
then leaves at most that one shared visible slot. This is the purpose
of \code{StepNine.few} and \code{paintPair}.

If all three columns of \(B\) are visible, one has its foot at \(A\).
In the move case all direct neighbours of this column within the current
bag lie in \(A\) or \(B\). The contacts with child bags require a
separate check. The choices are to keep a legal assignment
on the row or to move this column to an adjacent row, respecting the
same permission test at its destination. The rows congruent to \(2\)
modulo three act as centres. A move goes between a centre and a
neighbouring row. A centre reserves slot zero on the positive side
and slot one on the negative side for arrivals from the inner row.
The other slots serve arrivals from the outer row. When a column moves
outwards from a centre, a stationary column of that tripod must occupy
the reserved slot. The construction in \code{Drawing.sourceHeld} enforces these
conditions along each path.

\term{Inserting a moved column}
Let \(a,b\) be the consecutive source positions, in their spatial order.
Monotonicity between the rows fixes where to insert the column unless
a tripod in the destination sees both \(a,b\). There is at most one
such tripod on that side. At this tripod compare the contacts of
two of its columns with the outer paths. Assign each mediating child
bag to a single branch set to keep the branch sets disjoint. For the
resulting contact sets, contracting intervals of an outer path shows
that alternating contacts would give a forbidden minor. At most one
outer component contains both kinds of contact. Put components seeing
only the first column before the mixed component and those seeing only
the second after it whenever their inner contacts are tied. Orient
the free paths accordingly. Restoring the original contacts leaves an
exception when a single child bag witnesses both contacts. The order
request to that child resolves the tie.

For three columns the two pairwise choices must agree. For instance,
at a nonzero row with two earlier neighbours in the bag, the outer
paths touching the tripod also see the connected region of shallower
layers. A path touching both columns with feet at those two neighbours
would give a \(K_{3,3}\) minor. This restricts which paths can enter
both ordering decisions. The lemmas
\code{rankAll} and \code{rankZero} establish compatibility for nonzero
rows and row zero, respectively. The orders extend outwards without
changing a completed row. This is the local case analysis behind
\code{Origin.served}.

\newpage
\subsection{Ordering the bags and expanding the columns}

For a child bag let its \emph{support} be the columns of the parent
that touch it. The tripods of the support form a clique. Before the
moves their rows lie in at most two consecutive positions. After the
moves, assign each child a class and an integer \(k\). Initially a
support meeting a centre row has class~1, and all others have class~0.
There is one adjustment. Suppose a support contains a column moved
inwards to a centre and a column originally there. If the stationary
support columns there all avoid both the reserved slot and the arriving
slot, use class~0 with \(k\) the floor of the source row divided by
three. The resulting support columns satisfy the following restrictions.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}cll@{}}
\toprule
Class & Possible final row \(y\) & Slot restriction\\
\midrule
\(1\) & \(3k+1,\ 3k+2,\ 3k+3\) & none\\
\(0\) & \(3k,\ 3k+1\) & none\\
\(0\) & \(3k-1\) & \(j=1\) or \((j=2\text{ and }k>0)\)\\
\(0\) & \(3k+2\) & \(j=0\) or \((j=2\text{ and }k<0)\)\\
\bottomrule
\end{tabular}
\end{center}

For a fixed class and local colour, comparison of \(k\)'s agrees with
comparison of final rows. For class~1 this follows from the three
consecutive rows. Within a class~0 band the only congruent distinct
rows are the two boundary rows, whose allowed slots are disjoint. Two
successive bands of that class can meet only at \(3k+2=3(k+1)-1\).
Slot two there would require both \(k<0\) and \(k+1>0\), impossible
for integral \(k\). This proves the comparison used by \code{band\_order}.

Within a band, order distinct children according to the positions of
equal-coloured support columns. The local construction ensures that
the requirements are consistent. A single child sees at most one
ordered pair needing an internal order request. In turn, columns
receiving edges from the parent stay in their original rows and
preserve the prescribed order. The induction starts at the root with
no request. These are the conditions collected in \code{RelayPage}.

Apply the four-label forest ordering, using the two child classes as
in \cite[Lemma~1 and Theorem~1]{bekos}. Parent and child have different
labels. Siblings with equal labels have the same class and are ordered
by band, then by priority in that band. For two parent--child edges
with the same ordered labels, distinct parents impose the same order
on their children. For reversed labels the two comparisons across
matching labels agree strictly.

Use the bag label and local colour together, comparing bags first.
An edge within a bag has distinct local colours and equal bag labels
at its endpoints, so it cannot form a reversal with an interbag edge.
Its final row difference is at most one. Thus a reversal within one bag would
force equal source rows and equal target rows, contrary to the local
ordering. For edges between bags the forest order and the child requests
exclude reversals. This gives \(4\cdot3\cdot3=36\) tracks for \(J\).

\term{The last factor of three}
Give each vertex of \(P\) its column track and \(L\bmod3\), ordered
first by \(L\), then by column order, as in the layered construction
of \cite[Lemma~6]{pup}. Adjacent vertices in different columns have
distinct column tracks. Within a column they lie in consecutive layers,
so their residues differ. An edge changes \(L\) by at most one. Distinct
source layers of one track differ by at least three, so the target
layers stay in order. Reversing the edges gives the same test for the
target layers. With equal layers at each end, a reversal would either
reverse column edges in \(J\) or reverse the same column order.
Both are impossible. Restricting to \(G\) gives \(3\cdot36=108\)
tracks.

\newpage
\section{The maximum and the formal proof}

Let \(m_0\) be the least integer \(k\) such that every graph in the
class has a \(k\)-track layout. The construction gives \(m_0\le108\).
The obstruction gives \(m_0\ge12\), since a layout with fewer tracks
can be padded with empty tracks. By minimality some finite simple
planar graph has no \((m_0-1)\)-track layout. It does have an
\(m_0\)-track layout, so the maximum exists and equals \(m_0\).
This proves the theorem. \hfill\(\square\)

\term{Verification}
The proof file is available at \prooflink.
The theorem \code{PlanarTracks.bounds} quantifies over graphs on
\(\mathrm{Fin}\,n\) for every natural number \(n\). It asserts the
interval, a universal layout at the chosen value, and a graph attaining
that value. The following names locate the main steps in the file.

\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ll@{}}
\toprule
Step & Declaration in \code{PlanarTrackBounds.lean}\\
\midrule
Transfer to the countable graph & \code{Twelve.compactCanon}\\
Repeated copies and projections & \code{Twelve.colony}\\
Minimum degree cases & \code{Twelve.necessary}\\
Certificate check & \code{Twelve.FourLocal.impossible}\\
Infinite obstruction & \code{Twelve.obstruction}\\
Finite witness & \code{Twelve.badCanon}, \code{Twelve.canon\_planar}\\
Grid and parity & \code{GridTrack.gridSphere}\\
Local to global ordering & \code{GridTrack.Diag.Model.columns36}\\
Expansion and restriction & \code{GridTrack.planar108}\\
\bottomrule
\end{tabular}
\end{center}

The file uses Lean and Mathlib 4.33.1. The axiom report for the main
declaration lists \code{propext}, \code{Classical.choice} and
\code{Quot.sound}. The finite verification is part of the proof term.
The repository gives the build and kernel replay commands.

\term{Provenance and tools}
The four problem definitions are from the
\href{https://github.com/lefttosolve2/open-math-agents}{Left to Solve}
statement \code{e-track-number-planar}, credited to \code{@nlhoahiep}.
The grid reduction and parts of the tripod and bag arguments adapt
the author's earlier Lean file for that problem. The author contributed
the earlier proof and checked parts of the reasoning. OpenAI Codex was
used to develop the arguments, write and check Lean code, search the
literature and draft the text and Figure~1. The formal check applies to
the Lean statement and its proof.

\end{document}